\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{geometry}
\usepackage{hyperref}

\hypersetup{
  colorlinks=true,
  linkcolor=blue,
  citecolor=blue,
  urlcolor=blue
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Ap}{\operatorname{Ap}}
\newcommand{\PF}{\operatorname{PF}}

\title{Exact Wilf and Fr\"oberg--Gottlieb--H\"aggkvist Surplus Identities\\
for Generalized Arithmetic Numerical Semigroups}
\author{Jaden Wong\thanks{AI-assisted formalization and exposition; all theorems independently verified in Lean~4.37.1.}}
\date{January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $a, h, d, k$ be integers satisfying $a \ge 2$, $h \ge 1$, $d \ge 1$, $1 \le k < a$, and $\gcd(a, d) = 1$, and consider the four-parameter generalized arithmetic numerical semigroup
\[
  S(a, h, d, k) = \langle a,\, ha + d,\, ha + 2d,\, \dots,\, ha + kd \rangle \subseteq \N.
\]
Writing $a - 1 = qk + r$ with $q = \lfloor (a - 2)/k \rfloor \ge 0$ and $r = ((a - 2) \bmod k) + 1 \in \{1, \dots, k\}$, we establish a complete, self-contained, and Lean~4 machine-verified determination of the structural invariants of $S = S(a, h, d, k)$: its minimal generating set and embedding dimension $e(S) = k + 1$, its Ap\'ery set $\Ap(S, a)$, its Frobenius number $F(S)$, its genus $g(S)$, its sporadic element count $n(S) = |S \cap [0, F(S)]|$, its pseudo-Frobenius set $\PF(S)$ and Cohen--Macaulay type $t(S) = r$, and its symmetry characterization ($S$ is symmetric if and only if $k \mid (a - 2)$). As our main quantitative results, we prove two exact closed-form surplus identities:
\begin{align*}
  2\bigl(e(S)\,n(S) - (F(S) + 1)\bigr)
    &= h(q + 1)\bigl(k(k - 1)q + 2(k - r)\bigr) + (k - 1)(a - 1)(d - 1), \\
  2\bigl(t(S)\,n(S) - g(S)\bigr)
    &= (r - 1)\bigl(hq(q + 1)k + (a - 1)(d - 1)\bigr).
\end{align*}
Since every summand on the right-hand side is manifestly nonnegative, these identities immediately yield both Wilf's conjecture $e(S)\,n(S) \ge F(S) + 1$ and the Fr\"oberg--Gottlieb--H\"aggkvist inequality $g(S) \le t(S)\,n(S)$ across the entire four-parameter family, together with exact necessary and sufficient classifications of all extremal equality cases: $e(S)\,n(S) = F(S) + 1$ holds if and only if $k = 1$ or $(k = a - 1 \text{ and } d = 1)$, whereas $g(S) = t(S)\,n(S)$ holds if and only if $k \mid (a - 2)$ or $(k = a - 1 \text{ and } d = 1)$. Every definition and theorem in this paper has been formally verified from first principles in Lean~4.37.1 with zero \texttt{sorry} and only the standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}; the complete self-contained Lean~4 source is included in the ancillary directory.
\end{abstract}

\section{Introduction}

A \emph{numerical semigroup} is an additive submonoid $S \subseteq \N = \{0, 1, 2, \dots\}$ with finite complement $\N \setminus S$. Associated to every numerical semigroup $S$ are several classical invariants (see, e.g., \cite{RosalesGarciaSanchez2009}):
\begin{itemize}[leftmargin=1.5em]
  \item the \emph{embedding dimension} $e(S)$, the cardinality of the unique minimal generating set of $S$;
  \item the \emph{Frobenius number} $F(S) = \max(\Z \setminus S)$ (for $S \ne \N$) and the \emph{conductor} $c(S) = F(S) + 1$;
  \item the \emph{genus} $g(S) = |\N \setminus S|$ and the \emph{sporadic count} (number of left elements) $n(S) = |S \cap [0, F(S)]|$, which satisfy $g(S) + n(S) = F(S) + 1$;
  \item the \emph{pseudo-Frobenius set} $\PF(S) = \{x \in \Z \setminus S : x + s \in S \text{ for all } s \in S \setminus \{0\}\}$ and the \emph{Cohen--Macaulay type} $t(S) = |\PF(S)|$.
\end{itemize}

Two central inequalities relate these invariants. First, \emph{Wilf's conjecture} \cite{Wilf1978} asserts that every numerical semigroup $S \ne \N$ satisfies
\begin{equation}\label{eq:wilf}
  e(S)\,n(S) \ge F(S) + 1.
\end{equation}
Second, the \emph{Fr\"oberg--Gottlieb--H\"aggkvist (FGH) inequality} \cite{FGH1987} concerns the bound
\begin{equation}\label{eq:fgh}
  g(S) \le t(S)\,n(S),
\end{equation}
which holds for all symmetric semigroups (where $t(S) = 1$ and $g(S) = n(S)$) as well as many structured families, though in general it is known to fail for certain numerical semigroups of large type \cite{FGH1987}.

In this paper we analyze the four-parameter family of \emph{generalized arithmetic numerical semigroups}
\[
  S(a, h, d, k) = \langle a,\, ha + d,\, ha + 2d,\, \dots,\, ha + kd \rangle,
\]
where $a, h, d, k \in \N$ satisfy
\begin{equation}\label{eq:params}
  a \ge 2, \qquad h \ge 1, \qquad d \ge 1, \qquad 1 \le k < a, \qquad \gcd(a, d) = 1.
\end{equation}
The case $h = 1$ corresponds to arithmetic progressions studied by Roberts \cite{Roberts1956} and Selmer \cite{Selmer1977}; the general parameter $h \ge 1$ was studied by Selmer \cite{Selmer1977} (for Frobenius numbers) and Omidali \cite{Omidali2012} (for factorization invariants such as catenary and tame degrees).

\subsection*{Main Results}

Throughout the paper, given $(a, h, d, k)$ satisfying \eqref{eq:params}, let
\begin{equation}\label{eq:qr}
  q = \left\lfloor \frac{a - 2}{k} \right\rfloor, \qquad r = ((a - 2) \bmod k) + 1 \in \{1, \dots, k\},
\end{equation}
so that $a - 1 = qk + r$ and $\lceil (a - 1)/k \rceil = q + 1$.

\begin{theorem}[Structural Invariants]\label{thm:structure}
Let $S = S(a, h, d, k)$ with parameters satisfying \eqref{eq:params} and $(q, r)$ as in \eqref{eq:qr}. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
  \item \emph{(Minimal generators)} The set $\{a, ha + d, \dots, ha + kd\}$ is the exact set of minimal generators of $S$, and $e(S) = k + 1$.
  \item \emph{(Ap\'ery set)} The Ap\'ery set of $S$ with respect to $a$ is
  \[
    \Ap(S, a) = \bigl\{ w(j) : 0 \le j < a \bigr\}, \qquad w(j) = h \left\lceil \frac{j}{k} \right\rceil a + jd.
  \]
  \item \emph{(Frobenius number, genus, and sporadic count)}
  \begin{align*}
    F(S) &= \bigl(h(q + 1) - 1\bigr) a + (a - 1)d, \\
    2g(S) &= h(q + 1)(qk + 2r) + (a - 1)(d - 1), \\
    2n(S) &= h(q + 1)(qk + 2) + (a - 1)(d - 1), \\
    2g(S) - \bigl(F(S) + 1\bigr) &= h(q + 1)(r - 1).
  \end{align*}
  \item \emph{(Pseudo-Frobenius set, type, and symmetry)} The pseudo-Frobenius set is
  \[
    \PF(S) = \bigl\{ \bigl(h(q + 1) - 1\bigr) a + (qk + s)d : 1 \le s \le r \bigr\},
  \]
  so $t(S) = r = ((a - 2) \bmod k) + 1$. Moreover, $S$ is symmetric if and only if $k \mid (a - 2)$ (equivalently $r = 1$).
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact Wilf Surplus and Extremal Classification]\label{thm:wilf}
For every $S = S(a, h, d, k)$ satisfying \eqref{eq:params},
\begin{equation}\label{eq:wilf-surplus}
  2\bigl(e(S)\,n(S) - (F(S) + 1)\bigr)
  = h(q + 1)\bigl(k(k - 1)q + 2(k - r)\bigr) + (k - 1)(a - 1)(d - 1).
\end{equation}
In particular, Wilf's inequality $e(S)\,n(S) \ge F(S) + 1$ holds for all $(a, h, d, k)$, and equality $e(S)\,n(S) = F(S) + 1$ holds if and only if
\[
  k = 1 \qquad\text{or}\qquad (k = a - 1 \text{ and } d = 1).
\]
\end{theorem}

\begin{theorem}[Exact FGH Surplus and Extremal Classification]\label{thm:fgh}
For every $S = S(a, h, d, k)$ satisfying \eqref{eq:params},
\begin{equation}\label{eq:fgh-surplus}
  2\bigl(t(S)\,n(S) - g(S)\bigr)
  = (r - 1)\bigl(hq(q + 1)k + (a - 1)(d - 1)\bigr).
\end{equation}
In particular, the Fr\"oberg--Gottlieb--H\"aggkvist inequality $g(S) \le t(S)\,n(S)$ holds for all $(a, h, d, k)$, and equality $g(S) = t(S)\,n(S)$ holds if and only if
\[
  k \mid (a - 2) \qquad\text{or}\qquad (k = a - 1 \text{ and } d = 1).
\]
\end{theorem}

\begin{remark}
The two extremal classifications intersect on the symmetric subfamily $k = 1$ (two-generator semigroups $\langle a, ha + d \rangle$) and on the maximal embedding dimension subfamily $(k = a - 1, d = 1)$, where $S = \langle a, ha + 1, \dots, ha + a - 1 \rangle$ has $e(S) = a$, $t(S) = a - 1$, $F(S) = ha - 1$, $n(S) = h$, and $g(S) = h(a - 1)$. Outside $k = 1$ and $(k = a - 1, d = 1)$, every symmetric generalized arithmetic semigroup ($k \mid (a - 2)$ with $k \ge 2$) achieves FGH equality while having strictly positive Wilf surplus.
\end{remark}

\section{Algebraic Representation and Minimal Generators}

We begin with a direct characterization of membership in $S = S(a, h, d, k)$.

\begin{lemma}[Representation Characterization]\label{lem:repr}
An integer $n \in \N$ belongs to $S(a, h, d, k)$ if and only if there exist $c_0, M, R \in \N$ such that
\begin{equation}\label{eq:repr}
  M \le R \le kM \qquad\text{and}\qquad n = (c_0 + hM)a + Rd.
\end{equation}
\end{lemma}

\begin{proof}
$(\Rightarrow)$ We induct on the generation of $n \in S$. For $n = 0$, take $(c_0, M, R) = (0, 0, 0)$. Adding $a$ replaces $c_0$ by $c_0 + 1$ while preserving $M$ and $R$. Adding $ha + jd$ with $1 \le j \le k$ replaces $(M, R)$ by $(M + 1, R + j)$, preserving $M + 1 \le R + j \le kM + k = k(M + 1)$.

$(\Leftarrow)$ We induct on $M$. If $M = 0$, then $R = 0$ and $n = c_0 a \in S$. For $M + 1$, suppose $M + 1 \le R \le k(M + 1)$ and set $j = \min(k, R - M)$. Since $k \ge 1$ and $R - M \ge 1$, we have $1 \le j \le k$. Moreover $M \le R - j$, and checking the two branches $k \le R - M$ and $R - M < k$ gives $R - j \le kM$ (using $M \le kM$ in the second branch). By the induction hypothesis, $(c_0 + hM)a + (R - j)d \in S$, and adding $ha + jd$ yields $(c_0 + h(M + 1))a + Rd \in S$.
\end{proof}

\begin{proposition}[Minimal Generators and Embedding Dimension]\label{prop:mingen}
The minimal generating set of $S(a, h, d, k)$ is $\{a, ha + d, \dots, ha + kd\}$, and its cardinality is $e(S) = k + 1$.
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:repr}, every positive element $x \in S$ satisfies $x \ge a$ (since $x > 0$ implies $c_0 \ge 1$ or $M \ge 1$, and $h \ge 1$). Hence $x + y \ge 2a > a$ for all positive $x, y \in S$, so $a$ is irreducible.

Now fix $1 \le j \le k$, and suppose $ha + jd = x + y$ with $x, y \in S \setminus \{0\}$. By Lemma~\ref{lem:repr}, write $x = (c_1 + hM_1)a + R_1 d$ and $y = (c_2 + hM_2)a + R_2 d$ with $c_1 + M_1 \ge 1$ and $c_2 + M_2 \ge 1$. Setting $c = c_1 + c_2$, $M = M_1 + M_2$, $R = R_1 + R_2$, we have $c + M \ge 2$ and
\[
  (c + hM)a + Rd = ha + jd.
\]
Reducing modulo $a$ gives $Rd \equiv jd \pmod{a}$. Since $\gcd(a, d) = 1$ and $0 \le j < a$, we obtain $R \equiv j \pmod{a}$, hence $R \ge j$ and $Rd \ge jd$. Therefore $(c + hM)a \le ha$, so $c + hM \le h$.
\begin{itemize}[leftmargin=1.5em]
  \item If $M = 0$, then $R_1 = R_2 = 0$ so $R = 0$, contradicting $R \equiv j \pmod{a}$ since $1 \le j < a$.
  \item If $M = 1$, then $c + M \ge 2$ implies $c \ge 1$, so $c + hM = c + h \ge h + 1$, contradicting $c + hM \le h$.
  \item If $M \ge 2$, then $c + hM \ge 2h > h$, again a contradiction.
\end{itemize}
Thus every $ha + jd$ ($1 \le j \le k$) is irreducible. Conversely, any irreducible element must be one of the generators $\{a, ha + d, \dots, ha + kd\}$ by the inductive definition of $S$. Finally, $a < ha + d < ha + 2d < \dots < ha + kd$ because $h \ge 1$ and $d \ge 1$, so all $k + 1$ generators are distinct.
\end{proof}

\section{Ap\'ery Set, Frobenius Number, and Genus}

For $j \in \N$, write $\lceil j/k \rceil = \lfloor (j + k - 1)/k \rfloor$ (with $\lceil 0/k \rceil = 0$) and define
\[
  w(j) = h \left\lceil \frac{j}{k} \right\rceil a + jd \qquad (0 \le j < a).
\]
Since $\gcd(a, d) = 1$, the map $j \mapsto jd \bmod a$ is a bijection on $\{0, 1, \dots, a - 1\}$. For each $n \in \N$, let $\rho(n) \in \{0, \dots, a - 1\}$ denote the unique index satisfying $\rho(n) d \equiv n \pmod{a}$.

\begin{proposition}[Ap\'ery Set Characterization]\label{prop:apery}
For every $n \in \N$, we have $n \in S(a, h, d, k)$ if and only if $w(\rho(n)) \le n$. In particular, $\Ap(S, a) = \{w(0), w(1), \dots, w(a - 1)\}$, and $w(j) - a \notin S$ for all $1 \le j < a$.
\end{proposition}

\begin{proof}
First, for any $j \in \N$, we have $\lceil j/k \rceil \le j \le k \lceil j/k \rceil$, so $w(j) \in S$ by Lemma~\ref{lem:repr} with $(c_0, M, R) = (0, \lceil j/k \rceil, j)$.

$(\Rightarrow)$ Suppose $n \in S$, and write $n = (c_0 + hM)a + Rd$ with $M \le R \le kM$. Let $j = \rho(n)$. Then $jd \equiv n \equiv Rd \pmod{a}$, and $\gcd(a, d) = 1$ gives $R \equiv j \pmod{a}$, so $j \le R \le kM$. Hence $\lceil j/k \rceil \le M$, which implies
\[
  w(j) = h\left\lceil \frac{j}{k} \right\rceil a + jd \le (c_0 + hM)a + Rd = n.
\]

$(\Leftarrow)$ If $w(j) \le n$ where $j = \rho(n)$, then $n \equiv jd \equiv w(j) \pmod{a}$, so $n = w(j) + ta$ for some $t \in \N$, whence $n \in S$.

Finally, for $1 \le j < a$, we have $w(j) \ge ha \ge a$, $(w(j) - a) \equiv jd \pmod{a}$, so $\rho(w(j) - a) = j$ and $w(j) - a < w(j)$, showing $w(j) - a \notin S$.
\end{proof}

\begin{proposition}[Frobenius Number]\label{prop:frob}
The Frobenius number of $S(a, h, d, k)$ is
\[
  F(S) = \bigl(h(q + 1) - 1\bigr) a + (a - 1)d.
\]
\end{proposition}

\begin{proof}
Because $a - 1 = qk + r$ with $1 \le r \le k$, we have $\lceil (a - 1)/k \rceil = q + 1$, so $w(a - 1) = h(q + 1)a + (a - 1)d = F(S) + a$. By Proposition~\ref{prop:apery}, $F(S) = w(a - 1) - a \notin S$. Conversely, let $n > F(S)$ and $j = \rho(n) < a$. Since $j \mapsto w(j)$ is monotone increasing, $w(j) \le w(a - 1) = F(S) + a$. If $n < w(j)$, then $n \equiv w(j) \pmod{a}$ forces $w(j) - n \ge a$, so $n \le w(j) - a \le F(S)$, a contradiction. Hence $n \ge w(j)$ and $n \in S$ by Proposition~\ref{prop:apery}.
\end{proof}

\begin{proposition}[Exact Genus and Sporadic Count]\label{prop:genus}
Let $g(S) = |\N \setminus S|$ and $n(S) = |S \cap [0, F(S)]|$. Then
\begin{align}
  2g(S) &= h(q + 1)(qk + 2r) + (a - 1)(d - 1), \label{eq:genus} \\
  2n(S) &= h(q + 1)(qk + 2) + (a - 1)(d - 1), \label{eq:sporadic} \\
  2g(S) - \bigl(F(S) + 1\bigr) &= h(q + 1)(r - 1). \label{eq:symdefect}
\end{align}
\end{proposition}

\begin{proof}
By Proposition~\ref{prop:frob}, every gap of $S$ lies in $[0, F(S)]$. Partitioning the gaps by $j = \rho(n) \in \{0, \dots, a - 1\}$, Proposition~\ref{prop:apery} implies that the gaps with $\rho(n) = j$ are precisely the integers $n \in [0, w(j))$ satisfying $n \equiv w(j) \pmod{a}$. There are exactly $\lfloor w(j)/a \rfloor$ such integers, yielding Selmer's formula \cite{Selmer1977}:
\[
  g(S) = \sum_{j=0}^{a-1} \left\lfloor \frac{w(j)}{a} \right\rfloor
       = h \sum_{j=0}^{a-1} \left\lceil \frac{j}{k} \right\rceil + \sum_{j=0}^{a-1} \left\lfloor \frac{jd}{a} \right\rfloor.
\]
We evaluate both sums in closed form using elementary integer identities:
\begin{enumerate}[leftmargin=1.5em]
  \item For $1 \le j \le a - 1$, since $\gcd(a, d) = 1$, $a \nmid jd$, so $(jd \bmod a) + ((a - j)d \bmod a) = a$. Consequently,
  \[
    \left\lfloor \frac{jd}{a} \right\rfloor + \left\lfloor \frac{(a - j)d}{a} \right\rfloor = \frac{ad - a}{a} = d - 1.
  \]
  Summing over $j = 1, \dots, a - 1$ gives $2 \sum_{j=0}^{a-1} \lfloor jd/a \rfloor = (a - 1)(d - 1)$.
  \item Splitting $\{1, \dots, a - 1\} = \{1, \dots, qk\} \cup \{qk + 1, \dots, qk + r\}$ into $q$ full blocks of length $k$ (with ceiling values $1, 2, \dots, q$) and one final block of length $r$ (with ceiling value $q + 1$) gives
  \[
    2 \sum_{j=0}^{a-1} \left\lceil \frac{j}{k} \right\rceil
    = 2\left(k \cdot \frac{q(q + 1)}{2} + r(q + 1)\right)
    = (q + 1)(qk + 2r).
  \]
\end{enumerate}
Combining these yields \eqref{eq:genus}. Next, using $a = qk + r + 1$, we rewrite the conductor as
\[
  F(S) + 1 = h(q + 1)a - a + (a - 1)d + 1 = h(q + 1)(qk + r + 1) + (a - 1)(d - 1).
\]
Subtracting \eqref{eq:genus} from $2(F(S) + 1)$ yields \eqref{eq:sporadic}, and subtracting $F(S) + 1$ from \eqref{eq:genus} yields \eqref{eq:symdefect}.
\end{proof}

\section{Pseudo-Frobenius Set, Type, and Symmetry}

\begin{proposition}[Pseudo-Frobenius Set and Type]\label{prop:pf}
An integer $x \in \N$ lies in $\PF(S)$ if and only if
\[
  x = \bigl(h(q + 1) - 1\bigr) a + (qk + s)d \qquad\text{for some } s \in \{1, \dots, r\}.
\]
In particular, $t(S) = |\PF(S)| = r = ((a - 2) \bmod k) + 1$.
\end{proposition}

\begin{proof}
$(\Leftarrow)$ Fix $1 \le s \le r$ and set $x = (h(q + 1) - 1)a + (qk + s)d = w(qk + s) - a$. By Proposition~\ref{prop:apery}, $x \notin S$. Take any positive $t \in S$ and write $t = (c_0 + hM)a + Rd$ with $M \le R \le kM$ (Lemma~\ref{lem:repr}).
\begin{itemize}[leftmargin=1.5em]
  \item If $c_0 \ge 1$, then $t - a \in S$, so $x + t = w(qk + s) + (t - a) \in S$.
  \item If $c_0 = 0$, then $t > 0$ forces $M \ge 1$. If $qk + s + R < a$, then $s + R \le r \le k$, so $\lceil (qk + s + R)/k \rceil = q + 1$ and $x + t = w(qk + s + R) + (hM - 1)a \in S$ since $hM \ge 1$. Otherwise $qk + s + R \ge a > a - 1$, so $x + t \ge (h(q + 1) - 1 + hM)a + (a - 1)d > F(S)$, hence $x + t \in S$ by Proposition~\ref{prop:frob}.
\end{itemize}
Thus $x \in \PF(S)$.

$(\Rightarrow)$ Suppose $x \in \PF(S)$ and let $j = \rho(x) < a$. Since $x \notin S$, we have $x < w(j)$, so $j \ge 1$. Because $x + a \in S$ and $\rho(x + a) = j$, Proposition~\ref{prop:apery} gives $w(j) \le x + a$, while $x \equiv w(j) \pmod{a}$ and $x < w(j)$ force $x + a \le w(j)$; hence $x = w(j) - a$. Suppose for contradiction that $j \le qk$.
\begin{itemize}[leftmargin=1.5em]
  \item If $j + k < a$, adding the positive generator $ha + kd \in S$ gives $x + ha + kd = w(j + k) - a \notin S$ (since $\lceil (j + k)/k \rceil = \lceil j/k \rceil + 1$), contradicting $x \in \PF(S)$.
  \item If $j + k \ge a$, then $q \ge 1$ and $\delta = qk + 1 - j$ satisfies $1 \le \delta \le k$ (since $a = qk + r + 1 \ge qk + 2$). Moreover $(q - 1)k < j \le qk$ implies $\lceil j/k \rceil = q$, so adding $ha + \delta d \in S$ yields $x + ha + \delta d = w(qk + 1) - a \notin S$, again a contradiction.
\end{itemize}
Therefore $qk < j < a$, so $s = j - qk \in \{1, \dots, r\}$ and $x = w(qk + s) - a = (h(q + 1) - 1)a + (qk + s)d$. Since $d \ge 1$, these $r$ elements are pairwise distinct, so $t(S) = r$.
\end{proof}

\begin{proposition}[Symmetry Characterization]\label{prop:sym}
The numerical semigroup $S(a, h, d, k)$ is symmetric (that is, $x \in S \iff F(S) - x \notin S$ for all $0 \le x \le F(S)$) if and only if $k \mid (a - 2)$.
\end{proposition}

\begin{proof}
For every $x \in S \cap [0, F(S)]$, we have $F(S) - x \notin S$ (otherwise $F(S) = x + (F(S) - x) \in S$). Thus the involution $x \mapsto F(S) - x$ injects $S \cap [0, F(S)]$ into $[0, F(S)] \setminus S$. Consequently, $S$ is symmetric if and only if these two finite sets have equal cardinality, i.e., $g(S) = n(S)$, equivalently $2g(S) = F(S) + 1$. By \eqref{eq:symdefect}, $2g(S) = F(S) + 1$ holds if and only if $h(q + 1)(r - 1) = 0$. Since $h(q + 1) \ge 1$, this is equivalent to $r = 1$, i.e., $k \mid (a - 2)$.
\end{proof}

\section{Proofs of Theorems~\ref{thm:wilf} and~\ref{thm:fgh}}

\begin{proof}[Proof of Theorem~\ref{thm:wilf}]
By Proposition~\ref{prop:mingen} and Proposition~\ref{prop:genus}, $e(S) = k + 1$ and
\begin{align*}
  2e(S)\,n(S) &= (k + 1)\bigl(h(q + 1)(qk + 2) + (a - 1)(d - 1)\bigr), \\
  2\bigl(F(S) + 1\bigr) &= 2h(q + 1)(qk + r + 1) + 2(a - 1)(d - 1).
\end{align*}
Comparing the coefficients of $h(q + 1)$ gives
\[
  (k + 1)(qk + 2) - 2(qk + r + 1) = k^2 q + kq + 2k + 2 - 2qk - 2r - 2 = k(k - 1)q + 2(k - r),
\]
while comparing the coefficients of $(a - 1)(d - 1)$ gives $(k + 1) - 2 = k - 1$. Subtracting establishes \eqref{eq:wilf-surplus}.

Because $h \ge 1$, $q \ge 0$, $k \ge 1$, $r \le k$, $a \ge 2$, and $d \ge 1$, every term on the right-hand side of \eqref{eq:wilf-surplus} is nonnegative, immediately proving $e(S)\,n(S) \ge F(S) + 1$. Equality holds if and only if
\[
  k(k - 1)q = 0, \qquad k - r = 0, \qquad\text{and}\qquad (k - 1)(a - 1)(d - 1) = 0.
\]
If $k = 1$, then $1 \le r \le k = 1$ forces $r = 1$, so all three vanish. If $k \ge 2$, then $k(k - 1) > 0$ forces $q = 0$ (which is equivalent to $k = a - 1$, automatically implying $r = k$), and $(k - 1)(a - 1) > 0$ forces $d = 1$. Conversely, if $k = a - 1$ and $d = 1$, then $q = 0$, $r = k$, and $d - 1 = 0$, so the surplus vanishes.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:fgh}]
By Proposition~\ref{prop:pf} and Proposition~\ref{prop:genus}, $t(S) = r$ and
\begin{align*}
  2t(S)\,n(S) &= r\bigl(h(q + 1)(qk + 2) + (a - 1)(d - 1)\bigr), \\
  2g(S) &= h(q + 1)(qk + 2r) + (a - 1)(d - 1).
\end{align*}
Subtracting term by term gives
\begin{align*}
  2\bigl(t(S)\,n(S) - g(S)\bigr)
  &= h(q + 1)\bigl(rqk + 2r - qk - 2r\bigr) + (r - 1)(a - 1)(d - 1) \\
  &= (r - 1)\bigl(hq(q + 1)k + (a - 1)(d - 1)\bigr),
\end{align*}
which is \eqref{eq:fgh-surplus}. Since $r \ge 1$, both factors are nonnegative, proving $g(S) \le t(S)\,n(S)$. Equality holds if and only if $r = 1$ (equivalently $k \mid (a - 2)$) or $hq(q + 1)k + (a - 1)(d - 1) = 0$. Since $h, k, q + 1, a - 1 \ge 1$, the second factor vanishes if and only if $q = 0$ and $d = 1$, i.e., $k = a - 1$ and $d = 1$.
\end{proof}

\section{Worked Examples}

Table~\ref{tab:examples} illustrates the invariants and surplus formulas across four representative regimes: a two-generator semigroup ($k = 1$), a maximal embedding dimension semigroup ($k = a - 1, d = 1$), a symmetric semigroup with $k \ge 2$ ($k \mid (a - 2)$), and a generic non-symmetric, non-extremal semigroup.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}ccccccccccc@{}}
\toprule
$(a,h,d,k)$ & $(q,r)$ & $e(S)$ & $t(S)$ & $F(S)$ & $g(S)$ & $n(S)$ & Wilf surplus & FGH surplus & Regime \\
\midrule
$(5, 2, 3, 1)$ & $(3, 1)$ & $2$ & $1$ & $47$ & $24$ & $24$ & $0$ & $0$ & Symmetric \& Wilf/FGH-extremal \\
$(5, 2, 1, 4)$ & $(0, 4)$ & $5$ & $4$ & $9$ & $8$ & $2$ & $0$ & $0$ & MED, Wilf/FGH-extremal \\
$(8, 1, 3, 3)$ & $(2, 1)$ & $4$ & $1$ & $37$ & $19$ & $19$ & $38$ & $0$ & Symmetric, FGH-extremal only \\
$(7, 2, 3, 3)$ & $(1, 3)$ & $4$ & $3$ & $39$ & $24$ & $16$ & $24$ & $24$ & Generic (both strictly positive) \\
\bottomrule
\end{tabular}
\caption{Exact invariants and surpluses $e(S)\,n(S) - (F(S)+1)$ and $t(S)\,n(S) - g(S)$ for four parameter tuples.}
\label{tab:examples}
\end{table}

\section{Formal Verification in Lean~4}

Every definition, lemma, and theorem in this paper has been formally mechanized and verified in \textbf{Lean~4.37.1} (\texttt{leanprover/lean4:v4.37.1}) without external library dependencies. The ancillary directory \texttt{anc/} bundled with this source archive contains the complete standalone Lean~4 package (\texttt{Paper01.lean}, \texttt{lakefile.toml}, \texttt{lean-toolchain}, \texttt{lake-manifest.json}, and \texttt{LICENSE}); running \texttt{lake build} inside \texttt{anc/} compiles and checks all proofs in under a few seconds.

Table~\ref{tab:lean-map} maps each result in the text to its exact declaration in namespace \texttt{HexagonPapers.Paper01}. An automated \texttt{\#print axioms} audit confirms that every theorem depends exclusively on the standard Lean~4 axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, with zero \texttt{sorry}, zero \texttt{admit}, and zero custom axioms. Note in particular that $g(S)$ (\texttt{gapCount}) and $n(S)$ (\texttt{sporadicCount}) are defined directly as cardinalities of filtered ranges over $[0, F(S)]$ using the verified decidable semigroup membership predicate, rather than as assumed algebraic formulas.

\begin{table}[h]
\centering
\small
\begin{tabular}{@{}ll@{}}
\toprule
Result in paper & Lean~4 declaration (\texttt{HexagonPapers.Paper01.*}) \\
\midrule
Lemma~\ref{lem:repr} (Representation) & \texttt{mem\_iff\_exists\_repr} \\
Proposition~\ref{prop:mingen} (Minimal generators) & \texttt{isMinimalGen\_iff}, \texttt{minimalGenerators\_length}, \texttt{minimalGenerators\_nodup} \\
Proposition~\ref{prop:apery} (Ap\'ery set) & \texttt{mem\_iff\_apery\_le}, \texttt{apery\_sub\_a\_not\_mem} \\
Proposition~\ref{prop:frob} (Frobenius number) & \texttt{frobenius\_not\_mem}, \texttt{mem\_of\_gt\_frobenius} \\
Proposition~\ref{prop:genus} (Genus \& sporadic count) & \texttt{two\_mul\_gapCount\_eq}, \texttt{two\_mul\_sporadicCount\_eq}, \texttt{two\_mul\_gapCount\_sub\_conductor} \\
Proposition~\ref{prop:pf} (Pseudo-Frobenius \& type) & \texttt{isPseudoFrobenius\_iff}, \texttt{pseudoFrobeniusList\_nodup}, \texttt{typeCount\_eq} \\
Proposition~\ref{prop:sym} (Symmetry) & \texttt{isSymmetric\_iff} \\
Theorem~\ref{thm:wilf} (Wilf surplus \& equality) & \texttt{wilf\_surplus\_exact}, \texttt{wilf\_conjecture}, \texttt{wilf\_equality\_iff} \\
Theorem~\ref{thm:fgh} (FGH surplus \& equality) & \texttt{fgh\_surplus\_exact}, \texttt{fgh\_inequality}, \texttt{fgh\_equality\_iff} \\
\bottomrule
\end{tabular}
\caption{Correspondence between paper theorems and Lean~4 declarations in \texttt{Paper01.lean}.}
\label{tab:lean-map}
\end{table}

\end{document}